\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{microtype,xcolor}
\usepackage[textwidth=161mm,top=25mm,bottom=24mm,headheight=15pt,headsep=7mm]{geometry}
\definecolor{linkink}{RGB}{13,68,88}
\usepackage[unicode,colorlinks,allcolors=linkink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={The Izeki-Nayatani invariant of buildings of type A-tilde-2 with finite links},
  pdfauthor={Wenxuan Chen},
  pdfsubject={Metric geometry and spectral graph theory},
  pdfkeywords={CAT(0) space, Euclidean building, Izeki-Nayatani invariant, projective plane, weighted graph}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\CAT}{\mathrm{CAT}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\ang}{\operatorname{ang}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\tht}{\theta}
\newcommand{\ph}{\varphi}
\newcommand{\Gk}{\Gamma^{(k)}}
\newcommand{\subA}{\widetilde A_2}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries\@title\par\end{center}}
\renewcommand{\@setauthors}{\vskip9pt\begin{center}\large\href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip10pt}
\makeatother
\title[The Izeki--Nayatani invariant of buildings with finite links]{%
The Izeki--Nayatani invariant of buildings\\
of type \(\subA\) with finite links}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{17 December 2026}

\begin{document}
\begin{abstract}
\normalsize
Let \(Y\) be a complete simplicial Euclidean building of type
\(\subA\) whose vertex links are incidence graphs of projective planes of
order \(q\). We prove that its Izeki--Nayatani invariant is
\(1-\pi^2/(9\arccos^2(\sqrt q/(q+1)))\).
The same formula holds at the apex of the Euclidean cone over the
incidence graph of any finite projective plane. Adding the edge
midpoints to the vertices already disproves the proposed value of
Izeki and Nayatani. For the building of \(\PGL_3(\Q_p)\), the first
prime for which the invariant exceeds \(1/2\) is \(127\).
With at most \(k-1\) directions in each open edge, the unique optimal
probability on the unit link is the degree measure of the subdivision
into \(k\) equal segments. These values approach the supremum, which
no finite support attains. The proof turns the multipliers of a Gram
matrix problem into a reversible walk and uses a sharp spectral
bound for weighted bipartite graphs without quadrilaterals.
\end{abstract}
\maketitle

\section{Introduction}

At a vertex of the Euclidean building of \(\PGL_3(\Q_p)\), the directions
form a graph with edges of length \(\pi/3\). Izeki and Nayatani
computed the contribution of the uniform distribution on the vertices
of this graph to their invariant and conjectured that it is extremal.
The interior of each edge provides further directions. In the smallest
example, the incidence graph of the Fano plane, assigning half the mass
to the fourteen vertices and half to the twenty-one edge midpoints
already gives a larger value. We determine the supremum over all finite
configurations, allowing arbitrary directions, radii and masses.

\subsection{The invariant}
Let \(Y\) be a complete \(\CAT(0)\) space. A probability measure
\(\mu=\sum_i p_i\delta_{x_i}\) of finite support has a unique barycentre
\(b\), the minimizer of \(\sum_i p_i d(x_i,y)^2\) over \(y\in Y\).
For support of size at least two, set
\begin{equation}\label{eq:def}
 \delta(\mu)=\inf_F
 \frac{\big\|\sum_i p_i F(x_i)\big\|^2}{\sum_i p_i d(x_i,b)^2},
 \qquad
 \begin{aligned}
   \|F(x_i)\|&=d(x_i,b),\\
   \|F(x_i)-F(x_j)\|&\le d(x_i,x_j).
 \end{aligned}
\end{equation}
The maps take values in a real Hilbert space and need only be defined
on the support. The vectors span a finite dimensional space. A
realization always exists, for instance by taking all the images on a
single ray. Write \(\delta(Y,b)\) for the supremum over measures with
barycentre \(b\) and put \(\delta(Y)=\sup_b\delta(Y,b)\), with an
empty supremum taken to be zero. We always take measures in statements
about \(\delta\) or \(L_0\) to be probabilities with finite support of
size at least two. Izeki and Nayatani introduced this
invariant to compare spectral gaps for real functions and for maps
into Hadamard spaces \cite[Definition~5.1 and Lemma~5.2]{IN}.

\subsection{The exact value}
Give every edge of a graph \(\Gamma\) length \(\tht=\pi/3\), including
all its interior points in the metric realization. Write \(C(\Gamma)\)
for its Euclidean cone, with apex \(o\). For \(q\ge2\), put
\[
 \rho_q=\frac{\sqrt q}{q+1},\qquad
 \ph_q=\arccos\rho_q,\qquad
 D(q)=1-\frac{\tht^2}{\ph_q^2}.
\]

\begin{theorem}\label{thm:plane}
Let \(\Gamma\) be the incidence graph of a finite projective plane
of order \(q\). Then
\[
 \delta(C(\Gamma),o)=\delta(C(\Gamma))=D(q).
\]
If \(Y\) is a complete simplicial Euclidean building of type
\(\subA\) all of whose vertex links are such incidence graphs of
order \(q\), then \(\delta(Y)=D(q)\). In both spaces every measure of
finite support has invariant strictly smaller than \(D(q)\).
\end{theorem}

No transitivity assumption on the automorphism group of the plane
is needed. To describe the approximating measures, divide each edge
into \(k\) equal segments and denote the resulting graph by \(\Gk\).
On the unit sphere about \(o\), put mass proportional to the degree
at each vertex of \(\Gk\). Denote this probability by \(\nu_k\).

\begin{theorem}\label{thm:grid}
The barycentre of \(\nu_k\) is \(o\), and
\begin{equation}\label{eq:exact}
 \delta(\nu_k)=
 1-\frac{\sin^2(\tht/(2k))}{\sin^2(\ph_q/(2k))}.
\end{equation}
Among probabilities on the unit link with barycentre \(o\) and at
most \(k-1\) support points in each open edge, the unique maximizer
is \(\nu_k\). The values in \eqref{eq:exact} increase strictly to
\(D(q)\).
\end{theorem}

The locations can be chosen independently on different edges.
In particular, the smallest possible deficit under this restriction
is, by Taylor expansion,
\[
  D(q)-\delta(\nu_k)=\frac{\pi^2 D(q)}{108 k^2}+O_q(k^{-4}).
\]
At \(k=1\) we recover the uniform vertex measure. For the
building of \(\PGL_3(\Q_p)\), Izeki and Nayatani proposed
\begin{equation}\label{eq:original}
 \delta(C(\Gamma),o)=
      \frac{(\sqrt p-1)^2}{2(p-\sqrt p+1)}
      =\delta(\nu_1)
\end{equation}
in \cite[Conjecture~1, p.~29 of the preprint]{IN}.
The strict inequality \(\delta(\nu_2)>\delta(\nu_1)\) disproves
\eqref{eq:original} for every prime \(p\). In
Section~\ref{sec:geometry} we prove \eqref{eq:exact} directly,
before treating arbitrary measures.

Kondo \cite[Conjecture~2.3]{Kondo} records a weaker conjecture of
Izeki and Nayatani that the invariant of the building is less than
\(1/2\) for every prime. Following his Example~2.2, we understand the
building in his quotient notation to mean its full metric realization.
The quotient of \(\mathrm{PSL}_3(\Q_p)\) by
\(\mathrm{PSL}_3(\mathbb Z_p)\) itself describes a single vertex
orbit.
\begin{corollary}\label{cor:threshold}
For the building \(Y_p\) of \(\PGL_3(\Q_p)\),
\(\delta(Y_p)<1/2\) for \(p\le113\) and
\(\delta(Y_p)>1/2\) for \(p\ge127\).
At \(p=127\), a witness with barycentre at a vertex must use at
least six distinct directions in some open edge of its link.
Seven equal segments per edge suffice.
\end{corollary}

\subsection{An extremal property of incidence graphs}
Our bound holds on a larger class of links.
\begin{theorem}\label{thm:graphs}
Let \(d\ge3\) be an integer and let \(\Gamma\) be a finite connected
simple bipartite graph with at least one edge, maximum degree at most
\(d\) and no cycle of length four. Then
\[
 \delta(C(\Gamma),o)\le D(d-1).
\]
Equality holds precisely when \(\Gamma\) is the incidence graph of
a projective plane of order \(d-1\).
\end{theorem}

Here is how the positions of the points enter the upper bound.
Mark the support and the original vertices, and vary the masses on
these marks. At a positive maximum the Gram matrix problem for
\eqref{eq:def} supplies a quadratic form with just one negative
direction. Its edge terms carry angles that add when two consecutive
segments are joined. This reduces the form to a reversible walk on
the original graph. The optimality conditions bound each transition
probability by \(1/2\). Two tests on a single neighbourhood then give
a sharp bound on the second eigenvalue of the walk. It limits how
large the sums of the angles can be. Strict convexity shows why
the optimal segments must be equal.

The vertex calculation also appears in Izeki, Kondo and Nayatani
\cite[pp.~727--729]{IKN} and in the finite graph embedding problem
of Gomyou et al.\ \cite[Example~1]{Gomyou}. Tomar
\cite[Theorems~6.13--6.14 and Remark~6.15]{Tomar} studies bounds
uniform in the thickness and their dependence on the rank, and
explains a difficulty with using vertex pairs to control radial
distortion in higher rank. We keep the rank fixed and allow our
Hilbert space realization to depend on the probability.

\section{Balanced directions and subdivisions}\label{sec:geometry}

\subsection{Geometry of a link}
Throughout, \(\Gamma\) satisfies the graph hypotheses of
Theorem~\ref{thm:graphs}. Write \(d_\Gamma\) for the path metric and
\(a(x,y)=\min\{\pi,d_\Gamma(x,y)\}\). The cone distance is given by
\begin{equation}\label{eq:cone}
 d_C(rx,sy)^2=(r-s)^2+4rs\sin^2\!\big(a(x,y)/2\big),
 \qquad r,s\ge0.
\end{equation}
The graph has no embedded circuit shorter than \(2\pi\), hence is
\(\CAT(1)\). Its cone is complete and \(\CAT(0)\) by the cone
criterion \cite[II.3, Theorem~3.14 and II.5]{BH}.

Write \(\mu=\sum_i p_i\delta_{r_i x_i}\), and set
\(R=\sum_i p_i r_i\) and \(Q=\sum_i p_i r_i^2\).
For \(R>0\), form the direction probability \(w\) by discarding the
apex and assigning weight \(p_i r_i/R\) to \(x_i\), adding the
weights on repeated rays. The apex itself must map to zero when it
belongs to the support and is the barycentre.
Expanding \eqref{eq:cone} at a test point \(tu\) shows that the
average squared distance is
\[
 Q+t^2-2tR B_w(u),\qquad
 B_w(u)=\sum_x w_x\cos a(x,u).
\]
Thus \(\mu\) has barycentre \(o\) precisely when
\begin{equation}\label{eq:balance}
                 B_w(u)\le0\quad\text{for every }u\in\Gamma .
\end{equation}
This is the cone criterion for the barycentre in
\cite[Lemma~3.2]{Toyoda10}. We call such a probability on directions
balanced. For unit vectors
\(v,z\), put \(\ang(v,z)=\arccos\ip vz\).

If \(\mu\) has barycentre \(o\), an admissible map in
\eqref{eq:def} must send points on the same ray to multiples of a
common unit vector, by equality in the reverse triangle inequality.
For distinct rays, \eqref{eq:cone} makes the distance constraint
equivalent to \(\ang(F_x,F_y)\le a(x,y)\) for the respective unit
vectors. It follows that
\begin{equation}\label{eq:radial}
 \delta(\mu)=\frac{R^2}{Q}
 \min\left\{\left\|\sum_x w_x F_x\right\|^2:
 \|F_x\|=1,\ \ang(F_x,F_y)\le a(x,y)\right\}.
\end{equation}
Here \(x,y\) range over \(\supp w\), and \(R^2/Q\le1\).
Compactness of the set of Gram matrices gives the minimum. For the
corresponding reduction on a general Hadamard space, see
\cite[Lemma~6.30]{Tomar}.
When assigning unit vectors to \emph{all} the vertices
of \(\Gk\), it suffices to check the angular constraints on its edges.
The spherical triangle inequality along a shortest path gives all the
others.

\subsection{A boundary case of balance}
We shall need a realization on the whole graph even when the
probability is concentrated on a few directions. The construction
below uses the decomposition at a maximizing direction from
\cite[Lemma~6.31]{Tomar}.
\begin{lemma}\label{lem:boundary}
Suppose \(w\) is a balanced probability of finite support and
\(B_w(u)=0\) for some \(u\in\Gamma\). There is a map \(F\) from
\(\Gamma\) to the unit sphere in \(\R^3\) with
\(\sum_x w_xF_x=0\) and \(\ang(F_x,F_y)\le a(x,y)\) for all \(x,y\).
\end{lemma}
\begin{proof}
Put \(t_x=a(x,u)\). If \(0<t_x<\pi\), the shortest path from \(u\)
to \(x\) is unique by the girth condition. Denote its initial branch
by \(b(x)\). For each outgoing branch \(b\) set
\[
   M_b=\sum_{b(x)=b}w_x\sin t_x .
\]
The derivative of \(B_w\) at \(u\) into \(b\) equals
\(2M_b-\sum_{b'}M_{b'}\). Indeed, distances below \(\pi\) initially
decrease along their own branch and increase along any other one.
Directions with \(t_x=0\) or \(\pi\) contribute zero to the derivative.
As \(B_w\) attains its maximum at \(u\), no \(M_b\) exceeds the sum of
the others.

Consequently one can choose planar unit vectors \(z_b\) with
\(\sum_b M_b z_b=0\). We use here the elementary polygon criterion.
For lengths with sum \(T\) and maximum \(m\), the possible lengths of
the resultant fill \([\max(0,2m-T),T]\). Inductively, on adding a length
\(s\), the minimum becomes the distance from \(s\) to the previous
interval and the maximum increases by \(s\). Continuity fills the
interval between them.

Define
\[
        F_x=(\cos t_x,\sin t_x\,z_{b(x)}),
\]
with the last two coordinates zero when \(t_x=0\) or \(\pi\).
Both parts of the mean vanish. For points in the same branch, or if
one has \(t_x\) or \(t_y\) in \(\{0,\pi\}\), the image angle is
\(|t_x-t_y|\le a(x,y)\). In different branches the two paths from
\(u\), of lengths less than \(\pi\), can meet only at \(u\).
Their union is a simple path of length \(s=t_x+t_y\). Any shorter
path between its endpoints forms with it a subgraph containing a cycle,
so has length at least \(2\pi-s\). The angle of the images is at most
\(\min(s,2\pi-s)\) by the formula for \(F\), proving the assertion.
\end{proof}

\subsection{Balanced measures on a projective plane}
Let \(\Gamma\) now be the incidence graph of a projective plane of
order \(q\ge2\). There are \(n=q^2+q+1\) points and as many lines,
and the graph is \(d\)-regular with \(d=q+1\).

Any two edges lie on a common hexagon. In fact, write the flags as
\((P,L),(P',L')\). If the points and the lines are distinct and
there is no cross incidence, take the triangle on \(P,P',L\cap L'\).
If \(P\in L'\), take the triangle on \(P,P'\) and any other point
of \(L\), and interchange the flags for the opposite incidence.
For a common point take one further point on each line. For a common
line and distinct points take a third point off it. A single flag
extends to a triangle as well. Each hexagon is isometric, since a
shortcut to an arc of length at most \(\pi\) would give a cycle shorter
than \(2\pi\).

Write \(x_{PL}(t)\), \(0\le t\le\tht\), for the point at distance
\(t\) from \(P\) on the edge \(PL\). Computing on a common hexagon,
which is a circle of length \(2\pi\), gives
\begin{equation}\label{eq:sine}
 \cos a(u,x_{PL}(t))=
 \frac{\sin(\tht-t)}{\sin\tht}\cos a(u,P)
 +\frac{\sin t}{\sin\tht}\cos a(u,L)
\end{equation}
for every \(u\in\Gamma\).
For \(u\) a vertex, the average cosine against the uniform measures
on vertices of its own and the opposite type is, respectively,
\[
          \frac{3-n}{2n},\qquad \frac{d/2-q^2}{n}.
\]
Both are negative. Formula \eqref{eq:sine} applied in the test variable
extends negativity for each of the two measures to every \(u\).
For a uniform random flag, each endpoint is uniform in its type.
Applying \eqref{eq:sine} in the other variable gives strict negativity
for every fixed \(t\) averaged over the flags. The probability \(\nu_k\)
is a mixture of these distributions, so its barycentre is \(o\).
This argument uses only the incidence axioms.

\subsection{The subdivision spectrum}
A walk on an undirected graph with positive edge weights \(a_{ij}=a_{ji}\)
has transition matrix \(P_{ij}=a_{ij}/s_i\), where
\(s_i=\sum_j a_{ij}\). Its stationary weights are proportional to \(s_i\).
We order the real eigenvalues of \(P\) decreasingly, with multiplicity.
\begin{lemma}\label{lem:subdivide}
Suppose the graph is finite and connected and its second eigenvalue is
\(\cos\psi\), where \(0<\psi<\pi\). Replace each edge by a path of
\(k\) segments, each carrying the weight of the original edge.
The second eigenvalue becomes \(\cos(\psi/k)\).
\end{lemma}
\begin{proof}
We may suppose \(k>1\). For an eigenvalue \(\cos\alpha\) with
\(0<\alpha\le\psi/k\), the recurrence at interior vertices gives
\[
 f_j=\frac{\sin((k-j)\alpha) f_0+\sin(j\alpha) f_k}{\sin(k\alpha)}
       \qquad (0\le j\le k)
\]
on the path from \(0\) to \(k\). Thus the restriction to the original
vertices is nonzero. Substitution at an endpoint and the identity
\(\cos\alpha\sin(k\alpha)-\sin((k-1)\alpha)
=\sin\alpha\cos(k\alpha)\)
show that the restriction has eigenvalue \(\cos(k\alpha)\).
Hence \(\alpha<\psi/k\) is impossible. Conversely, for
\(\alpha=\psi/k\) the displayed formula extends any eigenfunction at
\(\cos\psi\). Connectedness gives simplicity of the eigenvalue \(1\).
\end{proof}

\subsection{The value for the degree measure}
Let \(B\) be the point by line incidence matrix and \(J\) the matrix
of ones. Since \(BB^{\mathsf T}=qI+J\), the second eigenvalue of
the simple walk on \(\Gamma\) is \(\rho_q=\sqrt q/d\).
By Lemma~\ref{lem:subdivide}, the second eigenvalue on \(\Gk\) is
\(\lambda_k=\cos(\ph_q/k)\).
For any assignment of unit vectors \(F_i\) to its vertices, with mean
\(m\) for \(\nu_k\), the Poincar\'e inequality gives
\begin{equation}\label{eq:poincare}
 (1-\lambda_k)(1-\|m\|^2)
 \le \frac12\,\mathbb E_{ij}\|F_i-F_j\|^2 .
\end{equation}
Here the expectation is uniform on undirected segments. This follows by
applying the spectral theorem to each coordinate of \(F-m\) with
stationary weights. For admissible maps the right hand side is at most
\(1-\cos(\tht/k)\). This proves the lower bound in \eqref{eq:exact}.

For equality, in the Euclidean space indexed by the points take
\[
  z_P=\frac{e_P-\one/n}{\sqrt{1-1/n}},\qquad
  z_L=\frac1{\sqrt q}\sum_{P\in L}z_P .
\]
The \(z_P\) sum to zero and distinct ones have inner product
\(-1/(n-1)\). Thus the \(z_L\) sum to zero, are unit vectors, and
\(\ip{z_P}{z_L}=\rho_q\) for every incident pair.
Place the subdivision vertices at equal angles on the short great
circle arc between \(z_P\) and \(z_L\). The sine interpolation of
Lemma~\ref{lem:subdivide} shows that each new layer, averaged over
the flags, has mean zero. Hence all the vectors \(z_i\) have mean
zero for \(\nu_k\). Set
\[
 D_k=1-\frac{1-\cos(\tht/k)}{1-\cos(\ph_q/k)},\qquad
 F_i=\sqrt{D_k}\,e_*+\sqrt{1-D_k}\,z_i ,
\]
where \(e_*\) is a unit vector orthogonal to the \(z_i\).
Now each segment has image angle \(\tht/k\), and the mean has squared
norm \(D_k\). This proves \eqref{eq:exact}. The strict increase follows
from the strict decrease of \(u\cot u\) on \((0,\pi/2)\), applied to the
logarithmic derivative of \(\sin(\tht x)/\sin(\ph_q x)\) for
\(0<x\le 1/2\). The limit is \(D(q)\). Uniqueness will follow
from Proposition~\ref{prop:strict}.

For \(k=2\) each original vertex has mass \(1/(4n)\) and each midpoint
has mass \(1/(2nd)\). In the Fano plane these are \(1/28\) and \(1/42\).
This gives a witness on \(35\) directions to the failure of
\eqref{eq:original} at \(p=2\).

\section{A weighted spectral bound}\label{sec:spectrum}

For an unweighted \(d\)-regular graph of girth six, Exoo, Kolokolnikov,
Janssen and Salamon \cite[Theorems~1.2 and~1.4, \S5.3]{EKJS} give the
bound \(d-\sqrt{d-1}\) on algebraic connectivity and show that equality
requires the Moore bound on the number of vertices. In terms of the
simple walk this gives \(\lambda_2\ge\sqrt{d-1}/d\).
In passing from the degree measure to an arbitrary probability we need
the same inequality for a walk that can lose edges and have unequal
transition probabilities.

Allow nonnegative symmetric weights \(a_{ij}\) on the edges, with
positive total weight. Delete the edges of zero weight and then the
isolated vertices. We use \(P\) for the walk on what remains and
write \(\lambda_2(P)\) for the second largest eigenvalue. The condition
we need is
\begin{equation}\label{eq:cap}
                 P_{ij}\le\tfrac12\quad\text{for every }i,j .
\end{equation}
In particular, the remaining vertices all have degree at least two.

\begin{theorem}\label{thm:weighted}
Under the graph hypotheses of Theorem~\ref{thm:graphs} and condition
\eqref{eq:cap},
\begin{equation}\label{eq:spectral}
             \lambda_2(P)\ge \frac{\sqrt{d-1}}{d}.
\end{equation}
Equality holds if and only if the original graph is the incidence
graph of a projective plane of order \(d-1\) and all its edges have
the same positive weight.
\end{theorem}
\begin{proof}
If the remaining graph is disconnected then \(\lambda_2(P)=1\).
Otherwise let \(X,Y\) be its two parts and put
\[
          W=\sum_{i\in X,\,j\in Y}a_{ij},\qquad
          p_i=s_i/W\quad(i\in X),\qquad
          l_j=s_j/W\quad(j\in Y).
\]
These are probability weights on the respective parts. The map
\(Kf(i)=\sum_{j\in Y}P_{ij}f(j)\) from \(\ell^2(Y,l)\) to
\(\ell^2(X,p)\) has adjoint given by the reverse transitions.
In these spaces \(P\) has off-diagonal blocks \(K,K^*\) and zero
diagonal blocks. The singular value \(1\) of \(K\) is simple by
connectedness. Each part contains at least two points, so the norm
of \(K\) on the orthogonal complement of the constants equals
\(\lambda=\lambda_2(P)\). In particular,
\begin{equation}\label{eq:conditional}
  \sum_{i\in X} p_i\|Kf(i)\|^2
         \le\lambda^2\sum_{j\in Y}l_j\|f(j)\|^2
       \qquad\text{if }\sum_{j\in Y}l_j f(j)=0 .
\end{equation}
The same inequality holds for vector values by applying it to each
coordinate.

Choose a vertex of greatest mass among the two parts, say \(i_0\in X\).
For its neighbourhood \(S\subset Y\), put
\[
 a=p_{i_0},\qquad L=\sum_{j\in S}l_j,\qquad
 \alpha=\frac{a}{L},\qquad \beta=\frac{L-a}{1-a}.
\]
We have \(L<1\). Indeed any other vertex in \(X\) has at least two
neighbours, at most one of them in \(S\) by the absence of
quadrilaterals. Moreover
\[
  a=\sum_{j\in S}l_jP_{ji_0}\le L/2,\qquad L\le da,\qquad
             1/d\le\alpha\le1/2 .
\]
Write \(t_i=P(i,S)\). We have \(t_{i_0}=1\) and
\(\sum_i p_i t_i=L\), so the conditional mean of \(t_i\)
away from \(i_0\) is \(\beta\).

\smallskip\noindent
\emph{First test.}
Apply \eqref{eq:conditional} to \(f=\one_S-L\). Averaging separately
on \(\{i_0\}\) and its complement gives
\[
 \lambda^2 L(1-L)\ \ge\ \sum_i p_i(t_i-L)^2
     \ \ge\ a(1-L)^2+(1-a)(\beta-L)^2
     =\frac{a(1-L)^2}{1-a}.
\]
It follows that \(\lambda^2\ge\alpha(1-\beta)\).

\smallskip\noindent
\emph{Second test.}
Each \(l_j\) in \(S\) is at most \(a\le L/2\). By the polygon
criterion in Lemma~\ref{lem:boundary}, we can assign a planar unit
vector \(u_j\) to each \(j\in S\) so that
\(\sum_{j\in S}l_j u_j=0\). Set \(f(j)=u_j\) on \(S\) and zero
elsewhere. A vertex \(i\ne i_0\) in \(X\) sees at most one nonzero
vector, hence \(\|Kf(i)\|=t_i\). We obtain
\[
   \lambda^2 L\ge\sum_{i\ne i_0}p_i t_i^2
                    \ge(1-a)\beta^2=(L-a)\beta .
\]
This gives \(\lambda^2\ge(1-\alpha)\beta\).

\smallskip
The two tests together show that
\[
 \lambda^2\ge\max\{\alpha(1-\beta),(1-\alpha)\beta\}
          \ge\alpha(1-\alpha)\ge\frac{d-1}{d^2}.
\]
Equality forces \(\beta=\alpha=1/d\). As \(L=da\), the vertex
\(i_0\) has \(d\) neighbours, each of maximal mass \(a\).
Repeating the argument at these neighbours proves that every remaining
vertex has the same mass and degree \(d\). Since \(\Gamma\) was
connected and had maximum degree at most \(d\), no edge was deleted.

Now any vertex can serve as \(i_0\). Equality in the second test
requires \(t_i=1/d\) for every other vertex on its side. Thus every
pair on that side has exactly one common neighbour. Given an edge
\(ij\), take another neighbour of \(j\) as \(i_0\), obtaining
\(P_{ij}=t_i=1/d\). This proves constancy of the edge weights.

The common neighbour property on both sides gives the point and line
axioms. Counting vertices at distance two gives \(1+d(d-1)\) on
each side. There are three noncollinear points, and the three lines
joining them miss \((d-2)^2\) points. This provides a quadrangle,
as \(d\ge3\). The plane has order \(d-1\). Conversely, its incidence
matrix gives the asserted eigenvalue as in Section~\ref{sec:geometry}.
\end{proof}

\begin{remark}\label{rem:cap}
A degree condition on the unweighted graph alone does not suffice.
On a hexagon give consecutive edges weights \(1,t,t^2,t^3,t^2,t\)
with \(0<t<1\). The normalized symmetric adjacency matrix has a
bipartite block
\[
  \frac1{1+t}\begin{pmatrix}
        1&0&\sqrt t\\ \sqrt t&\sqrt t&0\\0&t&\sqrt t
       \end{pmatrix}.
\]
One singular value is \(1\). The determinant and the sum of squares
of the entries give both remaining singular values as
\(\sqrt t/(1+t)\), which tends to zero.
\end{remark}

\subsection{A constant for the fixed graph}
Put
\begin{equation}\label{eq:gamma}
 \sigma_\Gamma=\inf\{\lambda_2(P):\ \text{edge weights satisfying
 \eqref{eq:cap}}\},\qquad
 \psi_\Gamma=\max\{\tht,\arccos\sigma_\Gamma\}.
\end{equation}
Use \(\sigma_\Gamma=1\) if no such weights exist. Then
\[
 \tht\le\psi_\Gamma\le\ph_{d-1}.
\]
The upper equality requires that \(\Gamma\) be a projective plane
incidence graph of order \(d-1\). Indeed, the infimum, when nonempty,
is attained. Normalize the total edge weight to one and take a
convergent subsequence of a minimizing sequence. The inequalities
\(2a_{ij}\le s_i\) pass to the limit. On the vertices of positive
limiting degree, the principal submatrices of
\((a_{ij}/\sqrt{s_i s_j})\) converge to the normalized matrix of the
limiting walk. By interlacing, its second eigenvalue is at most the
limiting infimum. Theorem~\ref{thm:weighted} now gives the claim.

\subsection{A quadratic form on unequal segments}
For \(0<\gamma<\pi\), define
\[
   H_\gamma(u,v)=\cot\gamma\,(u^2+v^2)-2\csc\gamma\,uv .
\]
This form decreases strictly with \(\gamma\) at every nonzero pair.
Indeed its eigenvalues in the fixed directions \((1,1)\) and
\((1,-1)\) are \(-\tan(\gamma/2)\) and \(\cot(\gamma/2)\).

Consider a nonempty subset of the original edges \(h\) of \(\Gamma\).
Give each retained edge a positive weight \(b_h\) and subdivide it
into a path with an angle \(\gamma_e\in(0,\pi)\) on each segment
\(e\). The weight stays constant along a path. Write \(e\subset h\)
for its segments.

\begin{lemma}\label{lem:paths}
Suppose the walk on the retained original edges satisfies
\eqref{eq:cap} and that \(\sum_{e\subset h}\gamma_e\ge\psi_\Gamma\)
on each of them. If
\begin{equation}\label{eq:pathform}
   \mathcal Q(f)=\sum_h b_h\sum_{e=ij\subset h}
                     H_{\gamma_e}(f_i,f_j)
\end{equation}
has at most one negative eigenvalue, at least one of these angle
sums equals \(\psi_\Gamma\). If \(\Gamma\) is the incidence graph of
a plane of order \(d-1\), every original edge is retained, all the
weights \(b_h\) agree, and every sum equals \(\psi_\Gamma\).
\end{lemma}
\begin{proof}
Write \(\psi=\psi_\Gamma\). On each path rescale the angles by a
common factor in \((0,1]\) so that they sum to \(\psi\). This can
only increase the form. For \(\xi,\zeta>0\), \(\xi+\zeta<\pi\),
completion of the square gives
\begin{equation}\label{eq:merge}
\begin{aligned}
  H_\xi(u,y)+H_\zeta(y,v)
     &= H_{\xi+\zeta}(u,v)\\
     &\quad+\frac{\sin(\xi+\zeta)}{\sin\xi\sin\zeta}
       \left(y-\frac{u\sin\zeta+v\sin\xi}{\sin(\xi+\zeta)}\right)^2 .
\end{aligned}
\end{equation}
Since \(\psi<\pi\), successive elimination of interior vertices
splits off positive squares. Each assignment at the original vertices
has a unique linear extension making all these squares zero. On these
extensions the new form is
\begin{equation}\label{eq:compressed}
  \sum_{h=ij} b_h H_\psi(f_i,f_j)
    =\frac{\ip f{(\cos\psi\,\mathrm{Id}-P)f}_{s}}{\sin\psi},
\end{equation}
where \(P\) is the walk on the retained original graph and the
inner product uses its weighted degrees \(s_i\).

The constant function gives a negative direction. A second eigenfunction
orthogonal to it gives a nonpositive direction, since
\(\lambda_2(P)\ge\sigma_\Gamma\ge\cos\psi\).
If this inequality were strict, the original form would already be
negative definite on a space of dimension two. Thus equality holds.
If every path was shortened, the form before shortening is strictly
smaller on the extension of the second eigenfunction, since that
function is nonzero at some endpoint. On the span of the two
extensions the new form is negative away from the second eigenfunction
line, so again the original form would be negative definite there.

For a plane of order \(q=d-1\), \(\cos\psi=\rho_q\) forces full
support and equal weights by Theorem~\ref{thm:weighted}. If a path
with point endpoint \(P_0\) was shortened, take
\(x=e_{P_0}-\one/n\). Since \(BB^{\mathsf T}=qI+J\), the vector
\((x,B^{\mathsf T}x/\sqrt q)\) is a second eigenfunction nonzero
there, giving the same contradiction.
\end{proof}

\section{The extremal probability and its walk}\label{sec:optimization}

Mark all the vertices of \(\Gamma\) and finitely many points of its
open edges. Let \(I\) be the marks and \(E\) the segments between
successive marks, of lengths \(t_e\). Balance is tested on the whole graph with
its original lengths. The constraints on the images will use a
second set of angles \(\alpha_e\in(0,\pi)\), chosen to satisfy
\begin{equation}\label{eq:anglebudget}
          \sum_{e\subset h}\alpha_e\ge\psi_\Gamma
               \qquad\text{on every original edge }h .
\end{equation}
Choose \(0<r\le1\) so that the allowed chord on every segment is at
least its original chord, that is,
\begin{equation}\label{eq:feasiblechord}
            r\sin(\alpha_e/2)\ge\sin(t_e/2)\qquad(e\in E).
\end{equation}
Put \(c_e=1-r^2(1-\cos\alpha_e)\) and define
\[
 \mathcal K=\{G=G^{\mathsf T}\succeq0:\ G_{ii}=1,\
                   G_{ij}\ge c_e\ (e=ij\in E)\},\qquad
 f_r(w)=\min_{G\in\mathcal K}w^{\mathsf T}Gw .
\]
Thus on each segment we allow a chord of length at most
\(2r\sin(\alpha_e/2)\). The matrices are indexed by all of \(I\),
including marks of zero mass. This lets us vary the weights without
changing the inner problem.

\begin{proposition}\label{prop:grid}
For every balanced probability \(w\) on \(I\),
\begin{equation}\label{eq:gridbound}
                       f_r(w)\le 1-r^2 .
\end{equation}
At \(r=1\) this gives unit vectors of weighted mean zero with angle
at most \(\alpha_e\) on each segment. For \(r<1\), if \(\Gamma\) is
the incidence graph of a plane of order \(d-1\), equality in
\eqref{eq:gridbound} holds precisely when every edge has equality in
\eqref{eq:anglebudget} and
\begin{equation}\label{eq:tanweights}
              w_i\ \propto\ \sum_{e\ni i}\tan(\alpha_e/2).
\end{equation}
\end{proposition}

\begin{proof}
We may suppose that the set of balanced probabilities is nonempty.
It is compact, as is \(\mathcal K\), so \(f_r\) is continuous and has
a maximum \(\eta\) on this set. It suffices to consider
\(\eta>0\) and \(\eta\ge1-r^2\). Fix a maximizer \(w\).

We have \(B_w(u)<0\) for every \(u\). Otherwise
Lemma~\ref{lem:boundary} would give a map with mean zero, feasible
by \eqref{eq:feasiblechord}.
By compactness of the graph, every probability sufficiently close to
\(w\) is balanced as well. Since \(B_w(i)\ge2w_i-1\), the support of
\(w\) has at least three vertices. Finally \(\eta<1\), as is seen by
taking \(G=(1-c')\mathrm{Id}+c'\one\one^{\mathsf T}\) for
\(\max(0,\max_e c_e)<c'<1\).

\smallskip\noindent
\emph{Choosing the minimizing Gram matrix.}
Among the matrices minimizing at \(w\) one can choose \(G\) with
\begin{equation}\label{eq:stationary}
 g=Gw\le\eta\one,\qquad g_i=\eta\quad(w_i>0).
\end{equation}
Indeed the vectors \(Gw\) from all minimizers form a compact convex
set. If it were disjoint from \(\{z:z\le\eta\one\}\), strict separation
would give a vector \(u\) with \(u^{\mathsf T}Gw>\eta\) for all such
\(G\), after normalization. The separating vector is nonnegative
because the latter set is unbounded in every negative coordinate
direction, so we may normalize it to have sum one.
For \(w_t=w+t(u-w)\), take a minimizing matrix \(G_t\).
Every limit point as \(t\downarrow0\) minimizes at \(w\). Thus
\((u-w)^{\mathsf T}G_t w\) is bounded below by a strictly positive
constant for small \(t>0\). Positivity of \(G_t\) gives
\[
 f_r(w_t)\ge w^{\mathsf T}G_t w+2t(u-w)^{\mathsf T}G_t w>\eta .
\]
This contradicts maximality, proving the inequality in
\eqref{eq:stationary}. Equality on the support follows by averaging.

\smallskip\noindent
\emph{The edge multipliers.}
There exist a real diagonal matrix \(D\) and a symmetric matrix \(A\)
with nonnegative entries, supported on segments \(e=ij\) with \(G_{ij}=c_e\),
such that
\begin{equation}\label{eq:dual}
             S=ww^{\mathsf T}+D-A\succeq0,\qquad SG=0 .
\end{equation}
We include the separation argument. For a symmetric positive
semidefinite matrix \(U\) consider the triples
\[
 (\diag U,z,t),\qquad z_{ij}\le U_{ij}\ (ij\in E),\qquad
                  t\ge w^{\mathsf T}Uw ,
\]
where \(\diag U\) denotes its diagonal vector. Their union over \(U\)
is a closed convex cone. Indeed, bounded diagonal entries bound every
entry of \(U\). The point \((\one,(c_e)_{e\in E},\eta)\) lies on its boundary.
A nonzero supporting functional, nonnegative on this cone and zero at
the given point, has the form
\[
  y^{\mathsf T}\diag U-\sum_{ij\in E}a_{ij}z_{ij}+\tau t ,
                 \qquad a_{ij},\tau\ge0.
\]
If \(\tau=0\), using the strictly feasible matrix with parameter
\(c'\) above forces all \(a_{ij}=0\). Arbitrary positive diagonal
matrices would then give \(y\ge0\), contrary to the functional being
nonzero and \(\sum_i y_i=0\). Normalize to \(\tau=1\). Set
\(D_{ii}=y_i\) and \(A_{ij}=A_{ji}=a_{ij}/2\) on every edge, with
all other entries zero. Testing against \(U\succeq0\) gives
\(S\succeq0\). At the optimum
\[
  \tr(SG)+\sum_{e=ij\in E} a_{ij}(G_{ij}-c_e)=0.
\]
Both terms are nonnegative. The second gives the support condition
on \(A\), and the first gives \(SG=0\), since
\(\|S^{1/2}G^{1/2}\|_{\mathrm{HS}}^2=\tr(SG)\).

\smallskip\noindent
\emph{Identifying the vertex masses.}
Call a segment \(e=ij\) active if \(A_{ij}>0\). Write \(c_{ij}=c_e\)
and put \(p_i=\sum_{j\sim i} A_{ij}(1-c_{ij})\).
The diagonal equations of \(SG=0\) and \eqref{eq:stationary} give
\[
      D_{ii}=\sum_{j\sim i} A_{ij} c_{ij}-\eta w_i,\qquad
      S\one=(1-\eta)w-p .
\]
The vector \(h=\eta\one-g\) is nonnegative and \(h^{\mathsf T}w=0\).
Since \(Sg=0\),
\[
 0\le h^{\mathsf T}Sh=\eta h^{\mathsf T}S\one
                 =-\eta h^{\mathsf T}p\le0.
\]
It follows that \(Sh=0\), and then \(S\one=0\) because \(\eta>0\).
In particular
\begin{equation}\label{eq:degrees}
                        p=(1-\eta)w .
\end{equation}
A mark has positive mass exactly when it is incident to an active
segment.

\smallskip\noindent
\emph{Angles and a quadratic form.}
Realize \(G\) by unit vectors \(F_i\), and put
\[
       m=\sum_i w_iF_i,\qquad
       X_i=\frac{F_i-m}{\sqrt{1-\eta}}\quad (i\in\supp w).
\]
We have \(\|m\|^2=\eta\) and \(\ip{F_i}{m}=\eta\) on the support.
Thus the \(X_i\) are unit vectors of weighted mean zero.
On an active segment \(e=ij\) let \(\gamma_e=\ang(X_i,X_j)\).
Then
\begin{equation}\label{eq:activeangle}
  1-\cos\gamma_e=\frac{1-c_e}{1-\eta}
              =\frac{r^2}{1-\eta}(1-\cos\alpha_e).
\end{equation}
In particular \(\gamma_e\ge\alpha_e>0\), strictly if \(\eta>1-r^2\).
The matrix \(S-ww^{\mathsf T}\) has at most one negative eigenvalue,
since it is nonnegative on \(w^\perp\). By \eqref{eq:degrees} its
quadratic form is
\begin{equation}\label{eq:inertia}
 \sum_{e=ij\ \mathrm{active}} A_{ij}
          \big(\cos\gamma_e(f_i^2+f_j^2)-2f_i f_j\big).
\end{equation}
Indeed, \(\sum_j A_{ij}\cos\gamma_{ij}=\sum_j A_{ij}-w_i=D_{ii}\)
on summing over active neighbours.
Also \(SG=0\) implies \(\sum_j S_{ij}F_j=0\), by taking inner
products with all the \(F_j\). Since \(S\one=0\) and the \(X_i\)
have mean zero, each coordinate of the \(X_i\) is in the kernel
of \(S-ww^{\mathsf T}\) on the support. Hence
\begin{equation}\label{eq:equilibrium}
   \sum_{j:\,A_{ij}>0} A_{ij}(X_j-\cos\gamma_{ij}\,X_i)=0 .
\end{equation}

\smallskip\noindent
\emph{The walk on the original graph.}
Discard the terms with \(\gamma_e=\pi\) in \eqref{eq:inertia}.
They are \(-A_{ij}(f_i+f_j)^2\), so the remaining form still has
at most one negative eigenvalue. Some terms remain. Indeed, covering
the support requires at least two distinct active segments. If all
angles were \(\pi\), the corresponding linear forms \(f_i+f_j\)
would span a space of dimension at least two, giving at least two
negative eigenvalues.

For each remaining segment put \(b_e=A_{ij}\sin\gamma_e>0\).
These numbers are the lengths of the summands in
\eqref{eq:equilibrium}, where the discarded segments contribute
zero. Thus each \(b_e\) is at most the sum of the others at either
endpoint. At an interior mark, both segments must therefore remain
with equal weights if either remains. This propagates along each
original edge, leaving a collection of complete paths, each with a
constant weight \(b_h\). At original vertices the same inequalities
give \eqref{eq:cap} for the walk with weights \(b_h\).

The remaining form is precisely \eqref{eq:pathform}. On each
retained path the sum of the \(\gamma_e\) is at least
\(\psi_\Gamma\) by \eqref{eq:anglebudget} and \eqref{eq:activeangle}.
If \(\eta>1-r^2\), every sum is strictly larger, contradicting
Lemma~\ref{lem:paths}. This proves \eqref{eq:gridbound}.

In the asserted equality case \(\eta=1-r^2>0\), so
\(\gamma_e=\alpha_e\) on active segments. Lemma~\ref{lem:paths}
forces every path to remain with the same weight and every angle
sum to equal \(\psi_\Gamma\). Finally \eqref{eq:degrees} gives
\[
   w_i=\sum_{j\sim i} A_{ij}(1-\cos\alpha_{ij})
       =\sum_{e\ni i} b_e\tan(\alpha_e/2),
\]
as required.

\smallskip\noindent
\emph{Sufficiency of the equality conditions.}
Suppose that on a plane every sum is \(\ph_{d-1}\), and write
\(m_i=\sum_{e\ni i}\tan(\alpha_e/2)\) and \(w_i=m_i/\sum_j m_j\).
The form \(\sum_{e=ij} H_{\alpha_e}(f_i,f_j)\) has exactly one
negative eigenvalue. Indeed, \eqref{eq:merge} splits off positive
squares, and in \eqref{eq:compressed} the simple walk has second
eigenvalue \(\cos\ph_{d-1}\). The matrix of the form sends \(\one\)
to \(-(m_i)_i\), so the form is nonnegative on
\(\sum_i m_i f_i=0\), the orthogonal complement of the negative
direction \(\one\) for this form. Since
\[
  H_\alpha(u,v)=\frac{(u-v)^2}{\sin\alpha}
                       -\tan(\alpha/2)(u^2+v^2),
\]
applying the inequality to the coordinates of any feasible vectors
minus their mean \(\bar F=\sum_i w_i F_i\) gives
\[
 (1-\|\bar F\|^2)\sum_i m_i
   \le\sum_{e=ij}\frac{\|F_i-F_j\|^2}{\sin\alpha_e}
   \le 2r^2\sum_e\tan(\alpha_e/2)=r^2\sum_i m_i .
\]
This proves the reverse inequality.
\end{proof}

\section{From subdivisions to cones and buildings}\label{sec:applications}

\subsection{A bound in terms of the number of marks}
For a balanced probability \(w\) of finite support on the graph, let
\(\widetilde\delta(w)\) be the infimum of \(\|\sum_x w_x F_x\|^2\)
over maps from the whole graph to a Hilbert unit sphere with
\(\ang(F_x,F_y)\le a(x,y)\). This is the quantity in
\cite[Definition~3.1]{Toyoda10}. For a measure \(\mu\) on the cone
with barycentre \(o\), let \(L_0(\mu)\) be the least \(L\ge1\) for
which a map on its support into a Hilbert space satisfies
\[
   \|F(v)\|=d_C(v,o),\qquad
   \int F\,d\mu=0,\qquad \Lip(F)\le L .
\]
The map can depend on \(\mu\). Once a feasible map exists, compactness
of Gram matrices gives the minimum.

\begin{proposition}\label{prop:strict}
Let \(w\) be the direction probability of \(\mu\) and suppose each
open edge contains at most \(k-1\) points of \(\supp w\). Put
\[
     R_k=\frac{\sin(\tht/(2k))}{\sin(\psi_\Gamma/(2k))}.
\]
Then, with \(R,Q\) as in \eqref{eq:radial},
\begin{equation}\label{eq:finitestrict}
 \delta(\mu)\le\frac{R^2}{Q}\widetilde\delta(w)
            \le\frac{R^2}{Q}(1-R_k^2),\qquad L_0(\mu)\le R_k^{-1}.
\end{equation}
For a projective plane of order \(q=d-1\), equality
\(\widetilde\delta(w)=1-R_k^2\) forces \(w=\nu_k\), and
\(\nu_k\) attains all bounds in \eqref{eq:finitestrict}.
\end{proposition}

\begin{proof}
Mark the support of \(w\) and all original vertices. Write \(t_e\)
for the length of a segment. We have \(1\ge R_k\ge\tht/\psi_\Gamma>2/3\)
by monotonicity of \(\sin t/t\). Put
\[
      h(t)=2\arcsin\big(\sin(t/2)/R_k\big),
      \qquad 0\le t\le 2\arcsin R_k .
\]
The domain contains \([0,\tht]\). The function \(h\) is convex,
strictly so if \(R_k<1\), since in the interior
\[
    h'(t)=\frac{\cos(t/2)}{\sqrt{R_k^2-\sin^2(t/2)}} .
\]
On each original edge pad the list of lengths with zeros to make
\(k\) entries. Jensen's inequality gives
\begin{equation}\label{eq:jensen}
        \sum_{e\subset h_0} h(t_e)\ge k h(\tht/k)=\psi_\Gamma
             \qquad\text{for each original edge }h_0 .
\end{equation}
Thus we may apply Proposition~\ref{prop:grid} with
\(\alpha_e=h(t_e)\) and any \(r\in[R_k,1]\), since
\eqref{eq:feasiblechord} holds with equality at \(r=R_k\).

Take \(r=R_k\), so \(c_e=\cos t_e\). Each feasible set of vectors
on the marks extends to the whole graph by following the shorter
spherical arc at constant speed on every segment, using a constant
map for equal endpoints. The speed is at most one, so the angular
constraints hold along all shortest paths. Restriction to the marks
gives the converse. Thus \(f_{R_k}(w)=\widetilde\delta(w)\).
Equation \eqref{eq:radial} and Proposition~\ref{prop:grid} now give
the first two inequalities. In the plane case \(R_k<1\), and equality
in \eqref{eq:jensen} on every edge forces exactly \(k\) equal segments
there. Formula \eqref{eq:tanweights} then gives \(w=\nu_k\).

Next take \(r=1\). The proposition gives centred unit vectors \(Z_x\)
on the marks with image angles at most \(h(t_e)\) on the segments.
For any two marks at angular distance \(a=a(x,y)\) we claim
\[
          \|Z_x-Z_y\|\le 2\sin(a/2)/R_k .
\]
This is immediate for \(a\ge 2\arcsin R_k\). Otherwise a shortest
path has length \(a\). Convexity and \(h(0)=0\) give
\(\sum h(t_e)\le h(a)\) along that path. The claim follows by the
spherical triangle inequality. Hence \(sx\mapsto sZ_x\) has Lipschitz
constant at most \(1/R_k\) by \eqref{eq:cone}, also for unequal
radii and at the apex. Its mean is zero by the definition of \(w\).

For a projective plane, \eqref{eq:exact} gives equality in the
bounds for \(\delta(\nu_k)\). With mean zero, \eqref{eq:poincare}
requires \(L^2\ge(1-\lambda_k)/(1-\cos(\tht/k))=R_k^{-2}\).
Thus the last bound is attained as well.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:grid}]
On the unit link \(R=Q=1\). The value and strict increase follow
from Section~\ref{sec:geometry}, and the proposition proves maximality
and uniqueness even when the positions of the marks vary.
\end{proof}

\begin{remark}\label{rem:prescribed}
One can also prescribe a common list of unequal lengths
\(t_1,\ldots,t_k\) on every edge of a plane of order \(q\), in order
from point to line. Choose \(s\in(\max_j\sin(t_j/2),1)\) such that
\[
   \alpha_j=2\arcsin(\sin(t_j/2)/s),\qquad
                          \sum_j\alpha_j=\ph_q .
\]
The sum decreases continuously from at least \(\pi\) to \(\tht\),
so \(s\) exists and is unique. The largest invariant among balanced
probabilities on these unit marks is \(1-s^2\). Indeed,
Proposition~\ref{prop:grid} with \(r=s\) gives the upper bound,
and its unique equality candidate \eqref{eq:tanweights} is balanced
by the flag averages of Section~\ref{sec:geometry}. All its marks
have positive mass, so the Gram minimum equals the invariant.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:graphs}]
Every finite support satisfies the hypothesis of
Proposition~\ref{prop:strict} for some \(k\). Since \(R_k\) tends to
\(\tht/\psi_\Gamma\) from above when \(\psi_\Gamma>\tht\), we get
\begin{equation}\label{eq:cont}
   \delta(C(\Gamma),o)\le 1-\tht^2/\psi_\Gamma^2
                         \le 1-\tht^2/\ph_{d-1}^2 .
\end{equation}
The case \(\psi_\Gamma=\tht\) gives zero directly.
Equality in the second bound requires a plane of order \(d-1\)
by \eqref{eq:gamma}. For such a plane \(\nu_k\) gives equality in
the limit, and each finite support gives strictly less.
\end{proof}

For a plane of order \(q\), Proposition~\ref{prop:strict} also gives
\[
     \sup_\mu L_0(\mu)=\ph_q/\tht,\qquad
     \widetilde\delta(\Gamma)=\sup_w\widetilde\delta(w)=D(q).
\]
The two suprema are over finite configurations centred at the apex
and balanced finite probabilities, respectively. Neither is attained.
The second equality sharpens the general comparison
\(\delta(C(\Gamma),o)\le\widetilde\delta(\Gamma)\) in
\cite[Proposition~4.4]{Toyoda10} to equality for these graphs.

\begin{remark}
The dependence of the centred realization on the weights is essential.
Suppose a single assignment of unit vectors on the link of a projective
plane centred every balanced distribution. Each nonincident point and
line are antipodal in the link, so their equal masses are balanced and
their images must be negatives of one another. For any two distinct
points, \(q^2-q\) lines avoid both. Hence all point images would coincide.
The uniform distribution on the points is balanced, a contradiction.
\end{remark}

\subsection{The limiting distribution}
If we extend the definition of \(\widetilde\delta(w)\) to balanced
Borel probabilities on a projective plane link, normalized arclength
\(\sigma\) attains the maximum \(D(q)\). Indeed, each \(\nu_k\)
integrates by the composite trapezoidal rule on each edge, averaged
over the edges. Thus \(\nu_k\) converges weakly to \(\sigma\),
which is balanced by \eqref{eq:balance}. For every admissible map
\(F\) on the graph,
\[
  \left\|\int F\,d\sigma-\int F\,d\nu_k\right\|\le\tht/(2k),
\]
by moving each half segment to its nearer endpoint. This gives
\(\widetilde\delta(\sigma)\ge\lim_k\delta(\nu_k)=D(q)\).

Conversely, mix any balanced Borel probability with a proportion
\(\varepsilon>0\) of the strictly balanced \(\nu_1\). Its cosine
averages are then uniformly negative. Moving the mixture to nearest
marks of a sufficiently fine equal subdivision changes these averages
by at most \(\tht/(2k)\), so preserves balance. The two steps change
the mean of any admissible \(F\) by at most \(2\varepsilon+\tht/(2k)\).
Taking the infimum of the norm of the mean, then letting \(k\) tend
to infinity and \(\varepsilon\) to zero, proves the upper bound.

An explicit minimizer for \(\sigma\) is
\[
        F=\sqrt{D(q)}\,e_*+(\tht/\ph_q)Z,
\]
where \(Z\) traverses the shorter great circle arc from \(z_P\) to
\(z_L\) at speed \(\ph_q/\tht\) on \(PL\), using the vectors from
Section~\ref{sec:geometry}. The speed of \(F\) is one on each edge,
and \(Z\) has mean zero by averaging its sine interpolation over
the flags.

\subsection{Tangent cones}
For a complete \(\CAT(0)\) space \(Y\), Toyoda
\cite[Proposition~A.3]{Toyoda} gives
\begin{equation}\label{eq:toyoda}
    \delta(Y)=\sup_{y\in Y}\delta(T_yY,o_y),
\end{equation}
where \(T_yY\) is the tangent cone and \(o_y\) its origin.
For the strict assertion we recall the measurewise comparison.
At the barycentre \(b\), the logarithm map preserves distance to
the base point and does not increase distances between points.
The first variation formula for the squared distance shows that the
image measure has barycentre \(o_b\). Indeed, the directional
derivatives of the mean squared distance are nonnegative, giving
\eqref{eq:balance} in the space of directions. This holds on its
completion by continuity. Pulling back a realization of the image
measure therefore gives
\(\delta(\mu)\le\delta((\log_b)_*\mu)\).
The image cannot have singleton support, since it is centred and
its second moment is positive.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:plane}]
At a vertex of \(Y\) the tangent cone is the cone over its link.
At a point in an open chamber the tangent cone is a Euclidean plane,
and at an interior point of an edge it is a line times a metric tree
formed by joining rays at a point. In the latter case a centred
measure has mean zero in the line factor, and the sums of weighted
radii along the branches in the tree factor satisfy the polygon
criterion. Place each ray on a planar ray so that the resulting
mean is zero. The distance between points on different rays can
only decrease. Taking the orthogonal sum with the line coordinate
gives an admissible map of mean zero. The same two local models
occur away from the apex of \(C(\Gamma)\).

Thus the nonvertex contributions in \eqref{eq:toyoda} are zero.
The formula follows from \eqref{eq:cont} and the matching lower
bound at the apex. The measurewise comparison and the strict apex
bound prove nonattainment for the building and for the cone.
The finite witnesses on the cone also give actual witnesses in
the building by scaling them into a small ball about a vertex, isometric
to a ball about the apex. The barycentre remains at the vertex by
convexity of the squared distance functional along geodesics.
\end{proof}

\subsection{The threshold at one half}
\begin{proof}[Proof of Corollary~\ref{cor:threshold}]
The function \(\sqrt q/(q+1)\) decreases for \(q>1\). We have
\(D(q)>1/2\) exactly when
\(\sqrt q/(q+1)<\cos(\sqrt2\,\pi/3)\).
We locate the crossing by the rational comparisons
\[
  \frac{\sqrt{123}}{124}<\frac{897}{10000}
  <\cos(\sqrt2\,\pi/3)<\frac{359}{4000}<\frac{\sqrt{122}}{123}.
\]
The outside comparisons follow by squaring. For the middle ones put
\(t=(3-2\sqrt2)\pi/6\) and use
\(t-t^3/6<\sin t<t-t^3/6+t^5/120\) with
\(3.14159<\pi<3.14160\) and \(1.41421<\sqrt2<1.41422\).
The first prime power beyond \(122\) is \(125\), and the first
prime is \(127\).

For \(p=127\), put \(s_k=\cos(\tht/k)\).
By \eqref{eq:exact}, \(\delta(\nu_k)>1/2\) is equivalent to
\(2s_k-1>\cos(\ph_{127}/k)\). The Chebyshev polynomial
\(T_k(\cos t)=\cos(kt)\) is strictly increasing on
\([\cos(\pi/k),1]\). With \(x=98883/100000\) and \(y=98481/100000\)
we have
\[
 \begin{aligned}
 T_7(x)&<\tfrac12, & T_7(2x-1)&>\tfrac{882}{10000}>\rho_{127},\\
 T_6(y)&>\tfrac12, & T_6(2y-1)&<\tfrac{88}{1000}<\rho_{127}.
 \end{aligned}
\]
These rational comparisons follow by the recurrence
\(T_{j+1}(u)=2uT_j(u)-T_{j-1}(u)\), starting at \(1,u\), and
by squaring for \(\rho_{127}\). All four arguments are in the
respective intervals of increase. Thus \(x<s_7\) and \(y>s_6\),
giving
\[
       \delta(\nu_6)<1/2<\delta(\nu_7).
\]
By \eqref{eq:finitestrict}, even allowing arbitrary radii, five
directions per open edge cannot suffice. The logarithm comparison
and the small ball construction transfer the two statements to \(Y_{127}\).
\end{proof}


\begin{thebibliography}{99}

\bibitem{BH}
M.~R. Bridson and A. Haefliger,
\emph{Metric Spaces of Non-Positive Curvature},
Grundlehren der mathematischen Wissenschaften, vol.~319,
Springer, Berlin, 1999. \doi{10.1007/978-3-662-12494-9}.

\bibitem{EKJS}
G. Exoo, T. Kolokolnikov, J. Janssen and T. Salamon,
Attainable bounds for algebraic connectivity and maximally connected
regular graphs, \emph{J. Graph Theory} \textbf{107} (2024), 522--549.
\doi{10.1002/jgt.23146}. Numbering refers to the preprint
\arxiv{2307.07308}.

\bibitem{Gomyou}
T. Gomyou, T. Kobayashi, T. Kondo and S. Nayatani,
Embedding and the first Laplace eigenvalue of a finite graph,
\emph{J. Comb. Optim.} \textbf{48} (2024), article 1.
\doi{10.1007/s10878-024-01191-1}. Preprint under the title
\emph{Optimal embedding and spectral gap of a finite graph},
\arxiv{2002.03584}. Example numbering refers to the preprint.

\bibitem{IKN}
H. Izeki, T. Kondo and S. Nayatani,
\(N\)-step energy of maps and the fixed-point property of random groups,
\emph{Groups Geom. Dyn.} \textbf{6} (2012), 701--736.
\doi{10.4171/GGD/171}.

\bibitem{IN}
H. Izeki and S. Nayatani,
Combinatorial harmonic maps and discrete-group actions on Hadamard spaces,
\emph{Geom. Dedicata} \textbf{114} (2005), 147--188.
\doi{10.1007/s10711-004-1843-y}.
Numbering and preprint pages refer to \arxiv{math/0410019v1} (2004).

\bibitem{Kondo}
T. Kondo,
\emph{Fixed-point property for \(\CAT(0)\) spaces},
\href{https://www.math.kyoto-u.ac.jp/preprint/2006/17kondo.pdf}{%
Kyoto University preprint 2006, no.~17}, 2006.

\bibitem{Tomar}
T.~S. Tomar,
\emph{A residually finite Kazhdan group with fixed points on
finite-dimensional CAT(0) spaces, and vector buildings as Hadamard
targets}, \href{https://hexagonmath.org/2612.00227v5}{Hexagon
2612.00227v5}, 2026.

\bibitem{Toyoda10}
T. Toyoda,
\(\CAT(0)\) spaces on which a certain type of singularity is bounded,
\emph{Kodai Math. J.} \textbf{33} (2010), 398--415.
\doi{10.2996/kmj/1288962550}. See also \arxiv{1010.1963v2}.

\bibitem{Toyoda}
T. Toyoda,
Fixed point property for a \(\CAT(0)\) space which admits a proper
cocompact group action, \emph{Kodai Math. J.} \textbf{39} (2016),
129--153. \doi{10.2996/kmj/1458651696}. See also \arxiv{1102.0729v4}.

\end{thebibliography}
\end{document}